\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=28mm,top=26mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{booktabs,array,enumitem,microtype,graphicx,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{fancyhdr}
\definecolor{ink}{HTML}{172B40}
\definecolor{water}{HTML}{006D6C}
\definecolor{brick}{HTML}{AE411F}
\definecolor{slate}{HTML}{4D6273}
\definecolor{hair}{HTML}{B5C8CD}
\usepackage[colorlinks=true,citecolor=water,linkcolor=water,urlcolor=water,pdftitle={Maximum crossings in bicyclic graphs},pdfauthor={Hongtai Chen}]{hyperref}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=1.75em}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{remark}
\newcommand{\mc}{\operatorname{max-cr}}
\newcommand{\fige}[2]{C_{#1}\vee C_{#2}}
\newcommand{\cy}[2]{C(#1,#2)}
\newcommand{\TT}[3]{\Theta(#1,#2,#3)}
\newcommand{\DB}[3]{D(#1,#2,#3)}

\newcommand{\key}[1]{\texttt{#1}}

\newcommand{\lowhead}[1]{\par\smallskip\noindent{\bfseries #1.}\enspace}
\tikzset{vtx/.style={circle,fill=ink,inner sep=1.7pt},thinline/.style={draw=ink,line width=.75pt},aa/.style={draw=water,line width=1.2pt,line join=round,line cap=round},bb/.style={draw=brick,line width=1.2pt,line join=round,line cap=round}}
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\color{ink}\bfseries\LARGE Maximum crossings in bicyclic graphs\par}
  \vspace{8pt}
  {\large Hongtai Chen\par}
  \vspace{2pt}
  {\small\href{https://orcid.org/0009-0008-6218-5430}{ORCID 0009-0008-6218-5430}\par}
\end{center}
\begin{abstract}
How many independent edge pairs of a bicyclic graph can cross in one simple drawing?
Let $P$ be their number and let $q$ count the four-cycles, including those with chords.
We construct, for every finite simple connected graph with one more edge than vertices,
a drawing with exactly $P-\max\{1,q\}$ crossings.
Each four-cycle forces a distinct missed pair, so the construction is optimal when $q>0$.
When $q=0$, it determines the maximum to within one crossing.
We give nineteen signed crossing lists, two local operations, and a uniform construction that also restores arbitrary attached trees.
For two even cycles meeting at a vertex, we further control the position of a single missed pair.
In $\fige{12}{12}$, at least 230 of the 248 independent pairs can each be the unique missed pair.
\end{abstract}

\section{Introduction}\label{sec:main}

In a \emph{simple drawing} on the sphere, vertices are distinct points and edges are simple arcs whose interiors avoid all vertices. Incident edges meet only at their common endpoint. Two independent edges meet in at most one point, a transverse crossing. No three edges have a common interior point. Deleting a point off the drawing gives the same problem in the plane.

The topological maximum crossing number $\mc(G)$ counts the largest number of crossings in such a drawing~\cite[Definition 1]{chimani}. Its natural upper bound is the number of independent pairs,
\[
 P(G)=\binom{|E(G)|}{2}-\sum_{v\in V(G)}\binom{\deg v}{2}.
\]
We call an independent pair that does not cross a \emph{missed pair}. A drawing with no missed pair is a thrackle.
Conway's thrackle conjecture asserts that a thrackle has at most as many edges as vertices~\cite{lps}.
This leads to a quantitative question already for graphs with just one excess edge. Does a single missed pair suffice when there is no local obstruction?

A connected graph is \emph{bicyclic} if $|E(G)|=|V(G)|+1$. Write $q(G)$ for the number of unoriented simple cycles of length four, whether induced or not. Throughout, graphs are finite and simple. The cycle rank is $|E|-|V|$ plus the number of components.

\begin{thm}\label{main}
Every connected bicyclic graph $G$ has a simple drawing with exactly $\max\{1,q(G)\}$ missed pairs. In particular,
\[
 \boxed{\quad P(G)-\max\{1,q(G)\}\ \le\ \mc(G)\ \le\ P(G)-q(G).\quad}
\]
\end{thm}

\noindent
This gives the exact maximum among drawings required to miss at least one pair. The distinction matters for a four-cycle-free graph, since a drawing with no missed pairs would disprove Conway's conjecture.

\newpage
\subsection{Consequences and prior work}
\begin{cor}\label{cor:exact}
If a connected bicyclic graph has a four-cycle or two vertex-disjoint odd cycles, then $\mc(G)=P(G)-\max\{1,q(G)\}$. The two inequalities of Theorem~\ref{main} also hold for a possibly disconnected graph of cycle rank two.
\end{cor}
\begin{proof}
The four-cycle statement follows at once. Two vertex-disjoint odd cycles with every pair of edges between them crossing would give two closed curves with odd intersection parity on the sphere, which is impossible~\cite{lps}. For the last assertion, join the components in a tree pattern by new bridges. The number of four-cycles stays fixed. Restrict the constructed drawing to the original edges. The upper bound below applies directly to any graph of cycle rank two.
\end{proof}

\begin{cor}\label{equiv}
Conway's thrackle conjecture is equivalent to $\mc(G)=P(G)-1$ for all four-cycle-free connected bicyclic graphs $G$.
\end{cor}
\begin{proof}
The conjecture would exclude $\mc(G)=P(G)$, so Theorem~\ref{main} gives the equality. Conversely, a thrackle with more edges than vertices has a connected component with positive excess. A spanning tree of this component and two further edges give a thrackled bicyclic graph. It has no four-cycle by Lemma~\ref{square} below, contrary to the equality.
\end{proof}

Chimani et al.~\cite{chimani} compare topological, rectilinear and convex maximum crossing numbers. We work in the topological setting. Misereh and Nikolayevsky~\cite[Section 2.1]{mn} describe inserting two vertices on an edge of a thrackle. We track the missed pairs under insertion and addition of a leaf, even at branch vertices. This lets a finite list of drawings handle all path lengths and attached trees.

Can the last crossing be achieved in some drawing? Filkovi\'c~\cite[Theorem 1.1]{fil} excludes thrackled connected bicyclic graphs with at most 16 vertices and thrackled pairs of even cycles of lengths at least six meeting at one vertex with total length at most 22. Thus Theorem~\ref{main} gives the exact maximum in those ranges.

Write $\TT{a}{b}{c}$ for three internally disjoint paths of lengths $a,b,c$ with common ends. Song reports that $\TT{4}{8}{8}$ cannot be thrackled~\cite[Proposition 3.3]{song1} and gives two further exclusions in~\cite[Theorem 1]{song2}, namely $\TT{2}{10}{10}$ and $\TT{3}{7}{11}$. With these exclusions, Theorem~\ref{main} yields maxima of $166$, $205$ and $185$, respectively, since $P=\binom{m}{2}-m-3$ for $m=a+b+c$. Our construction is independent of all these exclusions.

\subsection{The local obstruction}
\begin{lem}\label{square}
Every simple drawing of a graph of cycle rank at most two misses at least $q(G)$ pairs.
\end{lem}
\begin{proof}
If both independent pairs of a four-cycle crossed, the cyclic order of its self-crossings would be $xyxy$. Smooth at $x$ to close the two subwalks separately, without introducing a crossing. The resulting two curves cross precisely once, at $y$, contradicting intersection parity. If two different four-cycles used the same missed pair, its four ends would support both completions of those two edges to a four-cycle. Their union would contain $K_4$, which has cycle rank three. Thus the missed pairs forced by distinct four-cycles are distinct.
\end{proof}

\newpage
\section{Two operations preserving the missed pairs}\label{sec:ops}

Call an edge \emph{clean} if it lies in no missed pair. We keep the identities of all the original missed pairs during both operations.

\begin{lem}\label{ops}
Let $uv$ be clean in a simple drawing.
\begin{enumerate}[label=(\roman*)]
\item The edge $uv$ can be replaced by a path $uabv$ with two new internal vertices, so that all three new edges are clean.
\item One can attach a new leaf to $u$ so that the new edge is clean.
\end{enumerate}
In either case the missed pairs are exactly the old ones. At every old vertex that had a clean incident edge, there is still a clean incident edge.
\end{lem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=3.05cm,y=.78cm,font=\small]
\draw[draw=hair,densely dashed] (0,0)--(1,0);
\foreach \t in {-.48,0,.48} {
 \draw[thinline] (0,0)--(-.78,\t);
 \draw[thinline] (1,0)--(1.78,\t);}
\foreach \t in {.69,.85}{\draw[draw=slate,line width=.6pt] (\t,-.55)--(\t,2.44);}
\draw[aa] (0,0)--(1,1)--(1.25,0)--(1.25,-1);
\draw[bb] (1.25,-1)--(1.5,-1)--(1.5,2)--(-.50,2)--(-.50,-1);
\draw[aa] (-.50,-1)--(-.25,-1)--(-.25,0)--(0,1)--(1,0);
\foreach \x/\y/\a/\anchor in {0/0/u/above right,1/0/v/below left,1.25/-1/a/below,-.5/-1/b/below}
 \node[vtx,label={\anchor:$\a$}] at (\x,\y){};
\node[color=water] at (1.13,1.14) {$p$};
\node[color=brick,above] at (.33,2) {$q$};
\node[color=water] at (-.09,1.30) {$r$};
\end{tikzpicture}
\caption{Replacing $uv$ by $p,q,r$ in that order. The two grey transversals stand for crossings on $uv$. Each fan stands for all the other half-edges at the indicated endpoint.}\label{fig:op}
\end{figure}
\begin{proof}
Take small disjoint end discs and a narrow strip along $uv$. Away from the ends the strip meets the old drawing in separate transverse arcs, one for each crossing of $uv$. Within the discs the remaining incident arcs form fans. The two fans have no edge in common because the graph is simple.

For (i), in a chart with $u=(0,0)$ and $v=(1,0)$, replace $uv$ by the following three polylines, as in Figure~\ref{fig:op}.
\[
\begin{aligned}
p&:(0,0),(1,1),(5/4,0),(5/4,-1),\\
q&:(5/4,-1),(3/2,-1),(3/2,2),(-1/2,2),(-1/2,-1),\\
r&:(-1/2,-1),(-1/4,-1),(-1/4,0),(0,1),(1,0).
\end{aligned}
\]
Put the old transversals at distinct abscissas between $1/2$ and $1$. Place the fans near the negative and positive horizontal rays, respectively, in their old cyclic orders. The left fan meets $q,r$ once each, the right fan $p,q$ once each. Every transversal crosses all three strands. The only crossing of new strands is $p\cap r$. Rounding the bends locally, and transporting the chart to the strip and discs, preserves these incidences.

For (ii), start just to one side of $uv$ at $u$ and follow the strip to $v$. In its end disc go around $v$, crossing every other spoke once, and stop just short of $uv$ on the opposite side. This new edge meets precisely the independent edges required of it. In both operations all other old edges keep their mutual intersections.
\end{proof}

\newpage
\section{Nineteen finite drawings}\label{sec:drawings}

For the three types of cores we use the notation in Figure~\ref{fig:core}. Write $\cy{s}{t}$ for $\fige{s}{t}$, and $\DB{s}{t}{k}$ for disjoint cycles of lengths $s,t$ joined by a path of length $k\ge1$. Write $\TT{a}{b}{c}$ for three internally disjoint paths of lengths $a,b,c$ with the same two ends. At most one of $a,b,c$ is one. We use a letter followed by lengths for a specific drawing, for instance \key{D342} denotes a drawing of $\DB{3}{4}{2}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.87cm,y=.87cm,font=\small]
\begin{scope}[shift={(0,0)}]
\draw[aa] (-.79,0) circle (.79);
\draw[bb] (.79,0) circle (.79);
\node[vtx]at(0,0){};
\node at(-.79,0){$s$};\node at(.79,0){$t$};
\node at(0,-1.24){$\cy{s}{t}$};
\end{scope}
\begin{scope}[shift={(4.8,0)}]
\draw[aa](-1.5,0) .. controls (-.72,1.05) and (.72,1.05) .. (1.5,0);
\draw[thinline](-1.5,0)--(1.5,0);
\draw[bb](-1.5,0).. controls(-.72,-1.05) and(.72,-1.05)..(1.5,0);
\node[vtx]at(-1.5,0){};\node[vtx]at(1.5,0){};
\node at(0,.50){$a$};\node[fill=white,inner sep=1pt]at(0,0){$b$};\node at(0,-.48){$c$};
\node at(0,-1.24){$\TT{a}{b}{c}$};
\end{scope}
\begin{scope}[shift={(9.9,0)}]
\draw[aa](-1.32,0) circle (.65);\draw[bb](1.32,0) circle (.65);
\draw[thinline](-.67,0)--(.67,0);
\node[vtx]at(-.67,0){};\node[vtx]at(.67,0){};
\node at(-1.32,0){$s$};\node at(1.32,0){$t$};\node[above]at(0,0){$k$};
\node at(0,-1.24){$\DB{s}{t}{k}$};
\end{scope}
\end{tikzpicture}
\caption{The three abstract cores. The drawings needed for crossings are specified by the signed words in Appendix~\ref{sec:codes}.}\label{fig:core}
\end{figure}

\lowhead{Encoding a drawing}
Orient the edges and name them consecutively \key{A}, \key{B}, \key{C}, and so on. Give a cyclic order of the incident ends at every vertex of degree at least three. Give each edge a word listing, in order, the edges crossing it. A capital letter means that the tangent to the current edge followed by the tangent to the other edge is positively oriented. Use lower case for the opposite sign. Each pair occurs in both words with opposite signs, or in neither. A dash denotes the empty word.

\begin{lem}\label{rotation}
Suppose such words on a connected graph contain only independent pairs and each letter occurs at most once in a given word. Subdivide the edges at the $x$ prescribed crossings. At a crossing where $i$ lists $j$ in upper case, take the positive rotation $(i^+,j^+,i^-,j^-)$, with $+$ pointing along the oriented edge. Let $F$ count the cycles of the permutation on directed segments that reverses the segment and takes the next end in the positive rotation. Then these data give a simple drawing on the sphere if
\[
 (|V|+x)-(|E|+2x)+F=2.
\]
\end{lem}
\begin{proof}
Replace each vertex of the subdivision by an oriented disc and join corresponding ends by untwisted bands in the stated orders. The boundary components are precisely the cycles counted by $F$. Cap each with a disc. The resulting connected closed orientable surface has the displayed Euler characteristic, so it is a sphere. In every crossing disc join opposite ends transversely. The word conditions ensure the required simplicity.
\end{proof}

\lowhead{A short example}
In \key{T122}, orient \key{A} from $u$ to $v$, \key{BC} along $uxv$, and \key{DE} along $uyv$. The words are \key{- - d C -}. They specify a single crossing of \key{C} and \key{D}, leaving \key{B} and \key{E} as the unique missed pair. One may place $u,v,x,y$ at $(0,1),(2,1),(0,0),(2,0)$ and use straight edges.

\newpage
\begin{lem}\label{seeds}
The drawings in Table~\ref{tab:seeds} have exactly the indicated missed pairs. Every vertex has a clean incident edge. Each constituent cycle of a C or D drawing, the joining path of a D drawing and each of the three paths of a T drawing contain a clean edge, with two exceptions to the requirement. In \key{T133} the length-one path is exempt. In \key{T222F} the three paths need not be expanded.
\end{lem}

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{10pt}
\begin{tabular}{llrrrr}
\toprule
Drawing & Missed pairs & $x$ & $V'$ & $E'$ & $F$\\
\midrule
\key{C33} & \key{AE} & 4 & 9 & 14 & 7 \\
\key{C34} & \key{DF} & 9 & 15 & 25 & 12 \\
\key{C44} & \key{AC, EG} & 14 & 21 & 36 & 17 \\
\key{C46} & \key{AC} & 30 & 39 & 70 & 33 \\
\addlinespace[3pt]
\key{T122} & \key{BE} & 1 & 5 & 7 & 4 \\
\key{T123} & \key{DF} & 5 & 10 & 16 & 8 \\
\key{T133} & \key{AC, AF} & 9 & 15 & 25 & 12 \\
\key{T135} & \key{BD} & 23 & 31 & 55 & 26 \\
\key{T222F} & \key{AD, AF, DE} & 31 & 41 & 73 & 34 \\
\key{T224} & \key{AD} & 16 & 23 & 40 & 19 \\
\key{T333} & \key{AE} & 23 & 31 & 55 & 26 \\
\addlinespace[3pt]
\key{D331} & \key{AD} & 10 & 16 & 27 & 13 \\
\key{D332} & \key{AE} & 16 & 23 & 40 & 19 \\
\key{D341} & \key{DF} & 16 & 23 & 40 & 19 \\
\key{D342} & \key{DF} & 23 & 31 & 55 & 26 \\
\key{D441} & \key{AC, EG} & 22 & 30 & 53 & 25 \\
\key{D442} & \key{AC, EG} & 30 & 39 & 70 & 33 \\
\key{D461} & \key{AC} & 40 & 50 & 91 & 43 \\
\key{D462} & \key{AC} & 50 & 61 & 112 & 53 \\
\bottomrule
\end{tabular}
\caption{Subdivision counts for the nineteen drawings. For example, \key{AE} denotes the missed pair $\{\key{A},\key{E}\}$. The five auxiliary leaves of \key{T222F} are included.}\label{tab:seeds}
\end{table}

\begin{proof}
The full words appear in Appendix~\ref{sec:codes}. Delete from consideration every edge named in the second column when checking the clean incidences. The claimed incidences can then be read off the paths. For the crossing check, form the directed segments in word order. At every crossing of $i,j$, the ends pointing forward use the segments immediately after that crossing, and the backward ends use those immediately before it. Apply Lemma~\ref{rotation}. Table~\ref{tab:seeds} gives all the counts. Appendix~\ref{sec:codes} gives the complete counting rule and a short example of the file format. No negative search result is used in this check.
\end{proof}

\lowhead{Why one drawing has extra leaves}
The three four-cycles in $\TT{2}{2}{2}=K_{2,3}$ require three different missed pairs. A minimum choice of missed pairs can leave a vertex without a clean edge. We therefore supply a drawing with one additional leaf at every vertex, named \key{T222F}. Every leaf edge in this drawing is clean. Keeping the five edges temporarily lets us attach a tree at any of the five original vertices, even when several such trees are requested at the same time.

\newpage
\section{Proof of Theorem~\ref{main}}\label{sec:proof}

Delete vertices of degree one repeatedly. The remaining connected graph has minimum degree two, and deleting the leaves has preserved the excess of edges over vertices. Thus
\[
 \sum_v(\deg v-2)=2.
\]
There is either one vertex of degree four or a pair of vertices of degree three. Following the chains of degree-two vertices gives the three possibilities in Figure~\ref{fig:core}. At a single vertex of degree four there are two returning chains. With two vertices of degree three the number of chains between them is odd, hence one or three.

\lowhead{Two cycles}
For $\cy{s}{t}$ and $\DB{s}{t}{k}$, choose the base lengths according to the following rule, interchanging the two cycles when necessary.
\begin{center}
\begin{tabular}{ll}
\toprule
Target cycle lengths & Base cycle lengths\\
\midrule
Both odd & $(3,3)$\\
One odd and one even, odd first & $(3,4)$\\
Both four & $(4,4)$\\
Both even, larger one at least six, shorter first & $(4,6)$\\
\bottomrule
\end{tabular}
\end{center}
In the disjoint case take starting bridge length one for $k$ odd and two for $k$ even. The target lengths differ from the corresponding base lengths by nonnegative even numbers. Lemmas~\ref{ops} and~\ref{seeds} allow these increments independently. The two-miss drawings are used exactly when both target cycles have length four.

\lowhead{Three paths}
If all lengths are even, take \key{T222F} when all three lengths are two and \key{T224} otherwise, placing a longest path last. When exactly one length is odd, put it first and use \key{T122}. When exactly two are odd, put the even path second, the shorter odd path first, and use \key{T123}. Its single-edge path is clean. When all are odd, put the lengths in nondecreasing order. Use \key{T333} if the shortest length is at least three. If the shortest length is one, use \key{T133} for $(1,3,3)$ and \key{T135} otherwise.
Again all increments are nonnegative and even. The single-edge path of \key{T133} is never lengthened. A four-cycle consists of two paths of total length four. Three four-cycles occur precisely in $(2,2,2)$, and two occur precisely in $(1,3,3)$. All other cases have at most one.

\lowhead{Restoring the trees}
In the reverse order of the deletions, add each leaf by Lemma~\ref{ops}(ii). Every vertex is eligible throughout, since each vertex we add has a clean edge. In the case \key{T222F}, now discard the five auxiliary leaves. All missed pairs of that drawing belong to the original three paths, so the deletion preserves them. This gives exactly $\max\{1,q(G)\}$ missed pairs. Lemma~\ref{square} supplies the upper bound on crossings. \hfill$\square$

\medskip
The construction applies directly to a labelled input. Choices such as the ordering of equal-length paths, the traversal of a cycle or the clean edge used at each operation do not affect the asserted count.

\newpage
\section{Placing the missed pair on two even cycles}\label{sec:prescribed}

Let $s,t\ge6$ be even. Write $A_i$ and $B_j$ for the edges of $\cy{s}{t}$ in a traversal of each cycle from the common vertex $o$, starting the indices at zero. Call a pair \emph{mixed} if it uses one edge of each cycle. There are $st-4$ independent mixed pairs and
\[
 P=\frac{(s+t)(s+t-3)}{2}-4
\]
independent pairs in all. The two cycles \emph{alternate} at $o$ if their four ends occur in alternating order, and \emph{touch} otherwise.

\begin{lem}\label{parity}
The number of missed mixed pairs is odd exactly when the cycles alternate.
\end{lem}
\begin{proof}
In a small disc around $o$ connect the two ends of each cycle by a chord. The two closed curves have even intersection parity. The number of mixed crossings outside the disc is $st-4$ minus the number of missed mixed pairs. The chords add one crossing precisely for alternation. This is the parity argument for a full drawing in~\cite[Lemma 2.4]{fil}, with the missing pairs counted.
\end{proof}

\begin{prop}\label{proper}
For the alternating rotation the maximum number of crossings is $P-1$. For the touching rotation one can realize $P-1$ crossings with all mixed pairs present. If the rotation is touching and both cycles are themselves thrackled, the largest crossing count strictly below $P$ is $P-2$.
\end{prop}
\begin{proof}
Use drawings \key{X1}, \key{X11} and \key{X10} of Appendix~\ref{sec:extra}, respectively. Each permits even increments on either cycle by Lemma~\ref{ops}. Lemma~\ref{parity} gives the bounds in the first and last cases.
\end{proof}

\begin{figure}[ht]
\centering
\begin{minipage}{.455\linewidth}\centering
\resizebox{.90\linewidth}{!}{%
\begin{tikzpicture}[x=3.05cm,y=3.05cm,line cap=round,line join=round]
\draw[draw=water,line width=.73pt] (-0.152794,-0.174214) -- (-0.196190,-0.165694) -- (-0.225667,-0.161672) -- (-0.255691,-0.159307) -- (-0.277818,-0.158388) -- (-0.292048,-0.158917) -- (-0.315403,-0.161845) -- (-0.347881,-0.167175) -- (-0.372289,-0.172083) -- (-0.388626,-0.176571) -- (-0.416216,-0.187324) -- (-0.455058,-0.204342) -- (-0.484589,-0.218616) -- (-0.504809,-0.230145) -- (-0.529667,-0.245908) -- (-0.559164,-0.265903) -- (-0.577684,-0.279545) -- (-0.585225,-0.286835) -- (-0.596426,-0.309821) -- (-0.611285,-0.348505) -- (-0.621936,-0.382405) -- (-0.628378,-0.411524) -- (-0.626572,-0.463541) -- (-0.616517,-0.538458) -- (-0.603535,-0.596613) -- (-0.587629,-0.638005) -- (-0.556621,-0.692724) -- (-0.510512,-0.760770) -- (-0.473714,-0.806119) -- (-0.446224,-0.828771) -- (-0.383424,-0.858205) -- (-0.285311,-0.894422) -- (-0.203829,-0.918248) -- (-0.138977,-0.929684) -- (-0.051794,-0.934458) -- (0.057722,-0.932571) -- (0.131590,-0.925022) -- (0.169811,-0.911812) -- (0.218664,-0.887658) -- (0.278147,-0.852561) -- (0.316771,-0.825102) -- (0.334534,-0.805280) -- (0.355597,-0.778560) -- (0.379959,-0.744941) -- (0.394723,-0.722221) -- (0.399889,-0.710401) -- (0.405639,-0.693691) -- (0.411974,-0.672091) -- (0.415963,-0.652516) -- (0.418427,-0.626190);
\draw[draw=water,line width=.73pt] (0.418427,-0.626190) -- (0.395192,-0.630984) -- (0.377055,-0.634271) -- (0.356273,-0.637650) -- (0.339857,-0.640154) -- (0.327807,-0.641785) -- (0.308683,-0.643905) -- (0.282485,-0.646516) -- (0.263082,-0.648234) -- (0.250474,-0.649061) -- (0.228071,-0.645713) -- (0.195873,-0.638191) -- (0.170926,-0.630477) -- (0.153230,-0.622570) -- (0.133884,-0.613018) -- (0.112888,-0.601820) -- (0.101358,-0.594905) -- (0.099293,-0.592272) -- (0.096195,-0.580215) -- (0.092064,-0.558734) -- (0.089086,-0.539201) -- (0.087262,-0.521617) -- (0.093749,-0.486519) -- (0.108547,-0.433907) -- (0.123821,-0.391636) -- (0.139573,-0.359704) -- (0.160762,-0.312906) -- (0.187389,-0.251242) -- (0.205357,-0.207359) -- (0.214666,-0.181254) -- (0.224697,-0.152469) -- (0.235450,-0.121002) -- (0.241231,-0.103512) -- (0.242042,-0.100001) -- (0.241194,-0.082547) -- (0.238688,-0.051152) -- (0.235850,-0.022436) -- (0.232681,0.003600) -- (0.227586,0.034054) -- (0.220565,0.068926) -- (0.215335,0.089754) -- (0.211896,0.096539) -- (0.199600,0.110200) -- (0.178446,0.130740) -- (0.159634,0.147283) -- (0.143163,0.159829) -- (0.124123,0.173186) -- (0.102515,0.187351) -- (0.089777,0.194826) -- (0.085910,0.195611) -- (0.071351,0.195219) -- (0.046099,0.193649) -- (0.023524,0.191732) -- (0.003624,0.189470) -- (-0.026504,0.182768) -- (-0.066860,0.171628) -- (-0.096080,0.161947) -- (-0.114162,0.153726) -- (-0.142733,0.140116) -- (-0.181791,0.121120) -- (-0.210658,0.106793) -- (-0.229336,0.097136) -- (-0.261975,0.079380) -- (-0.308577,0.053527) -- (-0.344469,0.033262) -- (-0.369651,0.018586) -- (-0.402326,0.002455) -- (-0.442493,-0.015131) -- (-0.468888,-0.024862) -- (-0.481509,-0.026737) -- (-0.498995,-0.027613) -- (-0.521343,-0.027489) -- (-0.541193,-0.025372) -- (-0.567220,-0.019207);
\draw[draw=water,line width=.73pt] (-0.567220,-0.019207) -- (-0.542675,0.027459) -- (-0.526036,0.055778) -- (-0.509122,0.081306) -- (-0.496672,0.098541) -- (-0.488687,0.107482) -- (-0.468238,0.125008) -- (-0.435326,0.151116) -- (-0.407375,0.171985) -- (-0.384385,0.187616) -- (-0.350681,0.209797) -- (-0.306263,0.238530) -- (-0.274648,0.258602) -- (-0.255833,0.270013) -- (-0.224878,0.287994) -- (-0.181783,0.312542) -- (-0.149362,0.330663) -- (-0.127615,0.342356) -- (-0.092352,0.357099) -- (-0.043570,0.374893) -- (-0.007097,0.386317) -- (0.017068,0.391372) -- (0.049840,0.395947) -- (0.091218,0.400042) -- (0.119297,0.401490) -- (0.134075,0.400291) -- (0.164002,0.391664) -- (0.209078,0.375609) -- (0.245438,0.360626) -- (0.273082,0.346715) -- (0.305099,0.328364) -- (0.341489,0.305574) -- (0.362985,0.290409) -- (0.369589,0.282870) -- (0.383750,0.257322) -- (0.405469,0.213765) -- (0.423247,0.175259) -- (0.437085,0.141804) -- (0.452702,0.086594) -- (0.470100,0.009631) -- (0.480067,-0.048342) -- (0.482603,-0.087322) -- (0.481638,-0.140637) -- (0.477172,-0.208286) -- (0.471568,-0.254454) -- (0.464827,-0.279143) -- (0.454954,-0.308891) -- (0.441949,-0.343700) -- (0.432697,-0.365140) -- (0.427197,-0.373213) -- (0.415670,-0.385871) -- (0.398116,-0.403116) -- (0.383828,-0.415818) -- (0.372806,-0.423975) -- (0.356607,-0.433891) -- (0.335231,-0.445566) -- (0.319996,-0.452817) -- (0.310899,-0.455647) -- (0.295803,-0.458702) -- (0.274707,-0.461982) -- (0.258780,-0.463751) -- (0.248020,-0.464008) -- (0.233304,-0.463335) -- (0.214631,-0.461732) -- (0.198266,-0.459108) -- (0.177180,-0.453641);
\draw[draw=water,line width=.73pt] (0.177180,-0.453641) -- (0.143094,-0.475804) -- (0.118818,-0.495019) -- (0.092989,-0.518674) -- (0.073428,-0.538052) -- (0.060136,-0.553151) -- (0.043719,-0.574341) -- (0.024177,-0.601621) -- (0.011856,-0.620548) -- (0.006756,-0.631123) -- (0.003499,-0.655361) -- (0.002084,-0.693260) -- (0.003261,-0.724757) -- (0.007030,-0.749853) -- (0.015883,-0.781090) -- (0.029822,-0.818471) -- (0.041466,-0.842205) -- (0.050815,-0.852291) -- (0.079455,-0.865562) -- (0.127385,-0.882016) -- (0.169230,-0.892942) -- (0.204991,-0.898342) -- (0.275744,-0.884352) -- (0.381491,-0.850973) -- (0.466246,-0.815876) -- (0.530012,-0.779061) -- (0.601605,-0.730989) -- (0.681025,-0.671659) -- (0.726228,-0.632482) -- (0.737211,-0.613458) -- (0.748539,-0.501252) -- (0.760209,-0.295867) -- (0.766044,-0.106034) -- (0.766044,0.068246) -- (0.757427,0.262897) -- (0.740194,0.477918) -- (0.723467,0.599476) -- (0.707247,0.627570) -- (0.660386,0.673940) -- (0.582883,0.738586) -- (0.515769,0.787284) -- (0.459045,0.820034) -- (0.378692,0.851884) -- (0.274710,0.882834) -- (0.202149,0.896499) -- (0.161007,0.892878) -- (0.105656,0.878278) -- (0.036094,0.852696) -- (-0.010852,0.829678) -- (-0.035180,0.809221) -- (-0.069753,0.780719) -- (-0.114570,0.744169) -- (-0.145904,0.718922) -- (-0.163756,0.704979) -- (-0.200265,0.677484) -- (-0.255431,0.636439) -- (-0.300049,0.603572) -- (-0.334118,0.578885) -- (-0.377274,0.546152) -- (-0.429516,0.505374) -- (-0.463186,0.478140) -- (-0.478285,0.464448) -- (-0.506645,0.435887) -- (-0.548265,0.392455) -- (-0.581112,0.357146) -- (-0.605185,0.329960) -- (-0.631507,0.293384) -- (-0.660078,0.247416) -- (-0.675772,0.216393) -- (-0.678588,0.200316) -- (-0.679131,0.177782) -- (-0.677398,0.148793) -- (-0.671945,0.122743) -- (-0.658185,0.088076);
\draw[draw=water,line width=.73pt] (-0.658185,0.088076) -- (-0.623642,0.117701) -- (-0.601489,0.137221) -- (-0.580209,0.156510) -- (-0.565139,0.170445) -- (-0.556276,0.179023) -- (-0.535751,0.200305) -- (-0.503563,0.234288) -- (-0.476753,0.262983) -- (-0.455321,0.286389) -- (-0.424917,0.317423) -- (-0.385543,0.356084) -- (-0.358042,0.381906) -- (-0.342416,0.394888) -- (-0.310059,0.418392) -- (-0.260970,0.452419) -- (-0.221139,0.478954) -- (-0.190564,0.497997) -- (-0.147888,0.521998) -- (-0.093109,0.550957) -- (-0.055229,0.569543) -- (-0.034247,0.577755) -- (0.001586,0.588940) -- (0.052270,0.603099) -- (0.090973,0.612734) -- (0.117695,0.617848) -- (0.163170,0.619093) -- (0.227400,0.616472) -- (0.276381,0.611370) -- (0.310111,0.603790) -- (0.354816,0.588720) -- (0.410496,0.566162) -- (0.447673,0.548058) -- (0.466346,0.534407) -- (0.494214,0.504526) -- (0.531275,0.458412) -- (0.557909,0.420481) -- (0.574117,0.390730) -- (0.594436,0.298049) -- (0.618866,0.142437) -- (0.634474,0.006276) -- (0.641260,-0.110432) -- (0.643611,-0.241988) -- (0.641527,-0.388392) -- (0.636111,-0.472135) -- (0.627363,-0.493218) -- (0.604473,-0.527276) -- (0.567440,-0.574308) -- (0.535870,-0.609415) -- (0.509764,-0.632597) -- (0.477638,-0.656303) -- (0.439493,-0.680532) -- (0.415524,-0.692458) -- (0.405730,-0.692079) -- (0.393982,-0.689980) -- (0.380279,-0.686161) -- (0.371876,-0.682643) -- (0.368773,-0.679427) -- (0.364112,-0.670639) -- (0.357893,-0.656281) -- (0.353409,-0.643953) -- (0.350659,-0.633656) -- (0.350606,-0.611928) -- (0.353250,-0.578769) -- (0.357191,-0.551734) -- (0.362429,-0.530824) -- (0.365397,-0.503644) -- (0.366094,-0.470194) -- (0.364151,-0.448184) -- (0.359569,-0.437612) -- (0.350600,-0.424353) -- (0.337245,-0.408404) -- (0.322331,-0.395853) -- (0.297622,-0.382120);
\draw[draw=water,line width=.73pt] (0.297622,-0.382120) -- (0.283357,-0.411738) -- (0.273383,-0.431953) -- (0.262945,-0.452638) -- (0.255120,-0.467927) -- (0.249907,-0.477821) -- (0.240018,-0.495888) -- (0.225453,-0.522129) -- (0.213923,-0.542650) -- (0.205427,-0.557453) -- (0.188468,-0.580174) -- (0.163045,-0.610815) -- (0.142618,-0.633152) -- (0.127185,-0.647188) -- (0.107224,-0.663499) -- (0.082734,-0.682087) -- (0.066680,-0.693110) -- (0.059063,-0.696570) -- (0.035831,-0.701672) -- (-0.003017,-0.708416) -- (-0.036912,-0.713233) -- (-0.065857,-0.716122) -- (-0.099255,-0.718280) -- (-0.137108,-0.719707) -- (-0.159376,-0.719648) -- (-0.166057,-0.718103) -- (-0.184025,-0.708680) -- (-0.213277,-0.691381) -- (-0.238328,-0.675363) -- (-0.259179,-0.660626) -- (-0.282883,-0.641974) -- (-0.309442,-0.619406) -- (-0.324796,-0.604870) -- (-0.328942,-0.598365) -- (-0.335721,-0.582224) -- (-0.345131,-0.556447) -- (-0.352192,-0.534679) -- (-0.356901,-0.516922) -- (-0.361694,-0.497288) -- (-0.366568,-0.475778) -- (-0.368945,-0.463779) -- (-0.368822,-0.461291) -- (-0.365476,-0.449438) -- (-0.358905,-0.428219) -- (-0.352588,-0.408868) -- (-0.346525,-0.391386) -- (-0.336459,-0.367997) -- (-0.322390,-0.338704) -- (-0.311765,-0.319013) -- (-0.304586,-0.308925) -- (-0.292235,-0.293667) -- (-0.274712,-0.273238) -- (-0.261295,-0.258454) -- (-0.251982,-0.249314) -- (-0.236026,-0.235545) -- (-0.213425,-0.217146) -- (-0.189792,-0.199513) -- (-0.152794,-0.174214);
\draw[draw=brick,line width=.73pt] (-0.152794,-0.174214) -- (-0.121476,-0.136488) -- (-0.100505,-0.111039) -- (-0.079440,-0.085291) -- (-0.064057,-0.066397) -- (-0.054354,-0.054358) -- (-0.041965,-0.038895) -- (-0.026888,-0.020009) -- (-0.017107,-0.007698) -- (-0.012619,-0.001961) -- (-0.000325,0.012027) -- (0.019777,0.034268) -- (0.037044,0.052986) -- (0.051476,0.068182) -- (0.068633,0.085829) -- (0.088515,0.105926) -- (0.100596,0.117834) -- (0.104877,0.121554) -- (0.116664,0.134847) -- (0.135959,0.157714) -- (0.152546,0.178049) -- (0.166425,0.195853) -- (0.183022,0.218719) -- (0.202336,0.246648) -- (0.214141,0.264855) -- (0.218440,0.273338) -- (0.227770,0.298825) -- (0.242132,0.341316) -- (0.253923,0.378316) -- (0.263143,0.409824) -- (0.273024,0.446028) -- (0.283567,0.486928) -- (0.289191,0.510872) -- (0.289894,0.517858) -- (0.287969,0.544350) -- (0.283415,0.590345) -- (0.278642,0.631495) -- (0.273653,0.667799) -- (0.266009,0.711609) -- (0.255711,0.762927) -- (0.248211,0.794583) -- (0.243510,0.806579) -- (0.220578,0.829095) -- (0.179417,0.862134) -- (0.141818,0.888203) -- (0.107780,0.907302) -- (0.035675,0.920474) -- (-0.074497,0.927718) -- (-0.164410,0.925199) -- (-0.234063,0.912918) -- (-0.313915,0.891899) -- (-0.403964,0.862143) -- (-0.456538,0.839402) -- (-0.471636,0.823678) -- (-0.488412,0.798519) -- (-0.506865,0.763924) -- (-0.518431,0.729264) -- (-0.525451,0.677177);
\draw[draw=brick,line width=.73pt] (-0.525451,0.677177) -- (-0.558659,0.619629) -- (-0.582017,0.581155) -- (-0.606595,0.542571) -- (-0.625083,0.514423) -- (-0.637480,0.496710) -- (-0.661659,0.464862) -- (-0.697619,0.418877) -- (-0.726322,0.383102) -- (-0.747769,0.357536) -- (-0.771952,0.322173) -- (-0.798871,0.277013) -- (-0.814276,0.245964) -- (-0.818165,0.229028) -- (-0.812340,0.172476) -- (-0.796800,0.076310) -- (-0.779773,-0.008560) -- (-0.761258,-0.082132) -- (-0.731245,-0.171249) -- (-0.689735,-0.275911) -- (-0.658703,-0.340707) -- (-0.638149,-0.365640) -- (-0.603572,-0.397626) -- (-0.554972,-0.436666) -- (-0.518078,-0.462091) -- (-0.492890,-0.473903) -- (-0.457427,-0.486613) -- (-0.411691,-0.500222) -- (-0.379893,-0.507526) -- (-0.362035,-0.508523) -- (-0.334199,-0.506358) -- (-0.296385,-0.501031) -- (-0.268613,-0.495361) -- (-0.250881,-0.489349) -- (-0.212857,-0.472470) -- (-0.154538,-0.444723) -- (-0.106801,-0.420798) -- (-0.069644,-0.400695) -- (-0.020872,-0.371767) -- (0.039514,-0.334013) -- (0.079547,-0.307421) -- (0.099225,-0.291992) -- (0.132492,-0.273488) -- (0.179347,-0.251909) -- (0.214985,-0.238681) -- (0.239405,-0.233802) -- (0.273917,-0.231358) -- (0.318521,-0.231350) -- (0.349602,-0.233781) -- (0.367160,-0.238653) -- (0.396550,-0.251318) -- (0.437772,-0.271778) -- (0.469002,-0.289200) -- (0.490239,-0.303585) -- (0.518063,-0.326198) -- (0.552472,-0.357039) -- (0.575250,-0.379780) -- (0.586396,-0.394422) -- (0.605826,-0.420410) -- (0.633539,-0.457743) -- (0.654863,-0.486658) -- (0.669798,-0.507155) -- (0.686196,-0.529719) -- (0.704056,-0.554353) -- (0.713923,-0.568013) -- (0.715796,-0.570702) -- (0.723886,-0.572670) -- (0.738192,-0.573918) -- (0.751140,-0.573785) -- (0.762731,-0.572272) -- (0.792265,-0.522406) -- (0.839744,-0.424187) -- (0.897612,-0.281308) -- (1.000000,0.000000);
\draw[draw=brick,line width=.73pt] (1.000000,0.000000) -- (0.904010,0.263731) -- (0.846248,0.398250) -- (0.794719,0.491468) -- (0.760220,0.539321) -- (0.742749,0.541810) -- (0.723214,0.542302) -- (0.701614,0.540798) -- (0.689385,0.538094) -- (0.686526,0.534189) -- (0.672820,0.513464) -- (0.648268,0.475918) -- (0.625866,0.441428) -- (0.605617,0.409994) -- (0.582335,0.373316) -- (0.556023,0.331392) -- (0.540609,0.306418) -- (0.536094,0.298395) -- (0.518860,0.274531) -- (0.488906,0.234828) -- (0.462090,0.200304) -- (0.438414,0.170960) -- (0.409981,0.137137) -- (0.376792,0.098835) -- (0.356417,0.076332) -- (0.348858,0.069628) -- (0.328573,0.055205) -- (0.295564,0.033064) -- (0.267306,0.014926) -- (0.243799,0.000793) -- (0.211956,-0.016620) -- (0.171777,-0.037310) -- (0.144534,-0.050325) -- (0.130226,-0.055664) -- (0.107631,-0.061637) -- (0.076749,-0.068243) -- (0.053929,-0.071986) -- (0.039172,-0.072864) -- (0.022922,-0.073520) -- (0.005179,-0.073952) -- (-0.004662,-0.073932) -- (-0.006604,-0.073461) -- (-0.016658,-0.071388) -- (-0.034826,-0.067715) -- (-0.051489,-0.064386) -- (-0.066646,-0.061400) -- (-0.084514,-0.057982) -- (-0.105092,-0.054130) -- (-0.117485,-0.051885) -- (-0.121695,-0.051245) -- (-0.134365,-0.053643) -- (-0.155495,-0.059077) -- (-0.173900,-0.064671) -- (-0.189578,-0.070425) -- (-0.207834,-0.078755) -- (-0.228668,-0.089662) -- (-0.241049,-0.097371) -- (-0.244979,-0.101883) -- (-0.250695,-0.113248) -- (-0.258199,-0.131467) -- (-0.263517,-0.146894) -- (-0.266650,-0.159530) -- (-0.269567,-0.173894) -- (-0.272270,-0.189985) -- (-0.273327,-0.199285) -- (-0.272737,-0.201795) -- (-0.270344,-0.211190) -- (-0.266147,-0.227473) -- (-0.262368,-0.242022) -- (-0.259008,-0.254837) -- (-0.254307,-0.272308) -- (-0.248267,-0.294433) -- (-0.242851,-0.313755) -- (-0.235663,-0.338531);
\draw[draw=brick,line width=.73pt] (-0.235663,-0.338531) -- (-0.272572,-0.354459) -- (-0.298968,-0.360421) -- (-0.327155,-0.361726) -- (-0.348547,-0.360418) -- (-0.363145,-0.356497) -- (-0.383103,-0.345850) -- (-0.408420,-0.328477) -- (-0.425693,-0.313575) -- (-0.434923,-0.301143) -- (-0.447076,-0.276927) -- (-0.462154,-0.240925) -- (-0.472173,-0.212198) -- (-0.477134,-0.190745) -- (-0.481448,-0.164316) -- (-0.485114,-0.132910) -- (-0.486193,-0.113155) -- (-0.484683,-0.105049) -- (-0.483096,-0.089509) -- (-0.481433,-0.066533) -- (-0.480573,-0.048286) -- (-0.480517,-0.034768) -- (-0.481524,-0.014833) -- (-0.483595,0.011516) -- (-0.485633,0.030332) -- (-0.487638,0.041612) -- (-0.492517,0.058880) -- (-0.500270,0.082133) -- (-0.506792,0.099062) -- (-0.512084,0.109666) -- (-0.518119,0.121223) -- (-0.524897,0.133731) -- (-0.528831,0.140569) -- (-0.529918,0.141738) -- (-0.536443,0.146209) -- (-0.548405,0.153985) -- (-0.559472,0.160947) -- (-0.569642,0.167097) -- (-0.584718,0.174692) -- (-0.604699,0.183733) -- (-0.619008,0.189433) -- (-0.627643,0.191793) -- (-0.646428,0.196668) -- (-0.675361,0.204058) -- (-0.699126,0.210052) -- (-0.717723,0.214649) -- (-0.738360,0.219713) -- (-0.761040,0.225243) -- (-0.773754,0.228313) -- (-0.776503,0.228922) -- (-0.788028,0.234371) -- (-0.808330,0.244660) -- (-0.826660,0.254342) -- (-0.843018,0.263417) -- (-0.860826,0.273732) -- (-0.880082,0.285286) -- (-0.890592,0.291963) -- (-0.892358,0.293762) -- (-0.894476,0.303289) -- (-0.896947,0.320543) -- (-0.898463,0.336390) -- (-0.899023,0.350830) -- (-0.870170,0.400796) -- (-0.811901,0.486290) -- (-0.755067,0.562049) -- (-0.699665,0.628073) -- (-0.631171,0.699237) -- (-0.549583,0.775539) -- (-0.498095,0.816584) -- (-0.476707,0.822374) -- (-0.443643,0.824400) -- (-0.398903,0.822665) -- (-0.355164,0.814143) -- (-0.291059,0.791179);
\draw[draw=brick,line width=.73pt] (-0.291059,0.791179) -- (-0.253052,0.768772) -- (-0.224808,0.749778) -- (-0.193658,0.726729) -- (-0.169568,0.707980) -- (-0.152535,0.693529) -- (-0.133919,0.677369) -- (-0.113719,0.659500) -- (-0.102629,0.649381) -- (-0.100649,0.647013) -- (-0.093033,0.634046) -- (-0.079780,0.610481) -- (-0.067906,0.588793) -- (-0.057413,0.568982) -- (-0.045901,0.546132) -- (-0.033371,0.520242) -- (-0.026456,0.505019) -- (-0.025157,0.500464) -- (-0.021568,0.482363) -- (-0.015689,0.450716) -- (-0.010632,0.422278) -- (-0.006399,0.397049) -- (-0.001780,0.366410) -- (0.003224,0.330362) -- (0.005964,0.307989) -- (0.006439,0.299290) -- (0.008305,0.279247) -- (0.011560,0.247858) -- (0.014482,0.221742) -- (0.017070,0.200898) -- (0.020015,0.177984) -- (0.023318,0.153001) -- (0.025229,0.139175) -- (0.025750,0.136505) -- (0.027639,0.122678) -- (0.030898,0.097692) -- (0.033801,0.074777) -- (0.036349,0.053930) -- (0.039137,0.029243) -- (0.042168,0.000716) -- (0.043836,-0.016550) -- (0.044140,-0.022553) -- (0.043262,-0.036708) -- (0.041199,-0.059013) -- (0.039044,-0.077661) -- (0.036798,-0.092650) -- (0.029152,-0.122786) -- (0.016107,-0.168068) -- (0.004570,-0.204524) -- (-0.005462,-0.232152) -- (-0.026342,-0.280584) -- (-0.058071,-0.349819) -- (-0.083852,-0.403203) -- (-0.103683,-0.440736) -- (-0.129360,-0.486702) -- (-0.160883,-0.541101) -- (-0.181562,-0.575132) -- (-0.191398,-0.588797) -- (-0.211718,-0.613183) -- (-0.242522,-0.648291) -- (-0.267502,-0.675534) -- (-0.286658,-0.694912) -- (-0.311525,-0.718665) -- (-0.342102,-0.746793) -- (-0.362201,-0.764406) -- (-0.371823,-0.771501) -- (-0.397481,-0.776944) -- (-0.439174,-0.780732) -- (-0.474830,-0.780862) -- (-0.504449,-0.777331) -- (-0.565380,-0.737477) -- (-0.657624,-0.661299) -- (-0.762733,-0.552912) -- (-0.939693,-0.342020);
\draw[draw=brick,line width=.73pt] (-0.939693,-0.342020) -- (-0.939693,-0.033605) -- (-0.935078,0.129703) -- (-0.925848,0.250709) -- (-0.916889,0.318311) -- (-0.908201,0.332509) -- (-0.882364,0.355781) -- (-0.839376,0.388125) -- (-0.801997,0.412419) -- (-0.770225,0.428662) -- (-0.726645,0.447070) -- (-0.671255,0.467643) -- (-0.633380,0.479490) -- (-0.613020,0.482609) -- (-0.590242,0.485523) -- (-0.565045,0.488231) -- (-0.550769,0.489299) -- (-0.547415,0.488729) -- (-0.534082,0.484163) -- (-0.510772,0.475602) -- (-0.489825,0.467578) -- (-0.471241,0.460092) -- (-0.450912,0.451580) -- (-0.428839,0.442043) -- (-0.416708,0.436529) -- (-0.414518,0.435039) -- (-0.404649,0.425965) -- (-0.387102,0.409308) -- (-0.371166,0.393885) -- (-0.356841,0.379698) -- (-0.340974,0.363491) -- (-0.323566,0.345265) -- (-0.313832,0.334669) -- (-0.311772,0.331704) -- (-0.304729,0.318202) -- (-0.292703,0.294166) -- (-0.282060,0.272319) -- (-0.272800,0.252662) -- (-0.262469,0.229603) -- (-0.251066,0.203140) -- (-0.244629,0.187285) -- (-0.243156,0.182036) -- (-0.239002,0.165761) -- (-0.232166,0.138460) -- (-0.226267,0.114586) -- (-0.221305,0.094140) -- (-0.215791,0.071120) -- (-0.209724,0.045525) -- (-0.206317,0.030907) -- (-0.205568,0.027265) -- (-0.202365,0.013690) -- (-0.196708,-0.009817) -- (-0.191590,-0.030812) -- (-0.187014,-0.049295) -- (-0.180407,-0.074849) -- (-0.171769,-0.107475) -- (-0.163786,-0.136395) -- (-0.152794,-0.174214);
\filldraw[fill=ink,draw=white,line width=.35pt] (-0.152794,-0.174214) circle [radius=2.50pt];
\filldraw[fill=water,draw=white,line width=.35pt] (0.418427,-0.626190) circle [radius=1.68pt];
\filldraw[fill=water,draw=white,line width=.35pt] (-0.567220,-0.019207) circle [radius=1.68pt];
\filldraw[fill=water,draw=white,line width=.35pt] (0.177180,-0.453641) circle [radius=1.68pt];
\filldraw[fill=water,draw=white,line width=.35pt] (-0.658185,0.088076) circle [radius=1.68pt];
\filldraw[fill=water,draw=white,line width=.35pt] (0.297622,-0.382120) circle [radius=1.68pt];
\filldraw[fill=brick,draw=white,line width=.35pt] (-0.525451,0.677177) circle [radius=1.68pt];
\filldraw[fill=brick,draw=white,line width=.35pt] (1.000000,0.000000) circle [radius=1.68pt];
\filldraw[fill=brick,draw=white,line width=.35pt] (-0.235663,-0.338531) circle [radius=1.68pt];
\filldraw[fill=brick,draw=white,line width=.35pt] (-0.291059,0.791179) circle [radius=1.68pt];
\filldraw[fill=brick,draw=white,line width=.35pt] (-0.939693,-0.342020) circle [radius=1.68pt];
\end{tikzpicture}}\par\smallskip
\small\textbf{Touching.} Only $A_0,A_2$ miss.
\end{minipage}\hfill
\begin{minipage}{.455\linewidth}\centering
\resizebox{.90\linewidth}{!}{%
\begin{tikzpicture}[x=3.05cm,y=3.05cm,line cap=round,line join=round]
\draw[draw=water,line width=.73pt] (0.347238,-0.084709) -- (0.342719,-0.061347) -- (0.339881,-0.043113) -- (0.337217,-0.022221) -- (0.335362,-0.005719) -- (0.334317,0.006394) -- (0.333376,0.026205) -- (0.332540,0.053715) -- (0.332251,0.074360) -- (0.332511,0.088140) -- (0.329960,0.107839) -- (0.324600,0.133457) -- (0.319268,0.151432) -- (0.313964,0.161763) -- (0.302482,0.176561) -- (0.284822,0.195825) -- (0.270333,0.209356) -- (0.259015,0.217156) -- (0.239337,0.224329) -- (0.211298,0.230877) -- (0.189742,0.233332) -- (0.174670,0.231696) -- (0.148775,0.218920) -- (0.112058,0.195006) -- (0.083957,0.172613) -- (0.064472,0.151743) -- (0.040999,0.123357) -- (0.013539,0.087456) -- (-0.003371,0.063047) -- (-0.009732,0.050129) -- (-0.016459,0.035789) -- (-0.023554,0.020026) -- (-0.027259,0.011187) -- (-0.027577,0.009269) -- (-0.030010,-0.000371) -- (-0.034559,-0.017736) -- (-0.038816,-0.033631) -- (-0.042781,-0.048056) -- (-0.047868,-0.065488) -- (-0.054076,-0.085926) -- (-0.058120,-0.098549) -- (-0.059999,-0.103359) -- (-0.066448,-0.117523) -- (-0.077467,-0.141042) -- (-0.087222,-0.161464) -- (-0.095714,-0.178790) -- (-0.109121,-0.204432) -- (-0.127442,-0.238389) -- (-0.140979,-0.262685) -- (-0.149730,-0.277319) -- (-0.158197,-0.298717) -- (-0.166380,-0.326879) -- (-0.169945,-0.346895) -- (-0.168895,-0.358766) -- (-0.164583,-0.374721) -- (-0.157011,-0.394760) -- (-0.146959,-0.411988) -- (-0.128161,-0.433612);
\draw[draw=water,line width=.73pt] (-0.128161,-0.433612) -- (-0.116597,-0.421610) -- (-0.107092,-0.413005) -- (-0.095792,-0.403795) -- (-0.086694,-0.396796) -- (-0.079797,-0.392007) -- (-0.061932,-0.382398) -- (-0.033100,-0.367969) -- (-0.008564,-0.356359) -- (0.011676,-0.347567) -- (0.038537,-0.339111) -- (0.072021,-0.330992) -- (0.094400,-0.327507) -- (0.105674,-0.328656) -- (0.121740,-0.332964) -- (0.142596,-0.340429) -- (0.157201,-0.347100) -- (0.165556,-0.352976) -- (0.175694,-0.364131) -- (0.187615,-0.380565) -- (0.195008,-0.393576) -- (0.197873,-0.403167) -- (0.196362,-0.424330) -- (0.190474,-0.457067) -- (0.183327,-0.484046) -- (0.174921,-0.505266) -- (0.157207,-0.536124) -- (0.130185,-0.576617) -- (0.108162,-0.605310) -- (0.091136,-0.622200) -- (0.068140,-0.641724) -- (0.039172,-0.663880) -- (0.019569,-0.676939) -- (0.009332,-0.680901) -- (-0.004995,-0.688762) -- (-0.023411,-0.700521) -- (-0.036166,-0.709954) -- (-0.043260,-0.717059) -- (-0.051745,-0.727421) -- (-0.061620,-0.741039) -- (-0.067657,-0.750703) -- (-0.069856,-0.756413) -- (-0.071846,-0.769023) -- (-0.073625,-0.788532) -- (-0.074252,-0.804611) -- (-0.073726,-0.817261) -- (-0.070465,-0.835928) -- (-0.064468,-0.860610) -- (-0.058910,-0.878242) -- (-0.053791,-0.888823) -- (-0.039513,-0.901255) -- (-0.016076,-0.915537) -- (0.004112,-0.924110) -- (0.021050,-0.926972) -- (0.113909,-0.854533) -- (0.282686,-0.706794) -- (0.438031,-0.561969) -- (0.579941,-0.420059) -- (0.726045,-0.265888) -- (0.876342,-0.099456) -- (0.951264,-0.008876) -- (0.950809,0.005855) -- (0.886225,0.077701) -- (0.757512,0.206664) -- (0.632812,0.324469) -- (0.512125,0.431115) -- (0.380397,0.542630) -- (0.237628,0.659014) -- (0.159402,0.718651) -- (0.145719,0.721543) -- (0.119273,0.720610) -- (0.080063,0.715855) -- (0.036514,0.705879) -- (-0.035321,0.683087);
\draw[draw=water,line width=.73pt] (-0.035321,0.683087) -- (-0.084749,0.670610) -- (-0.121557,0.657875) -- (-0.162222,0.640722) -- (-0.193703,0.626091) -- (-0.215999,0.613980) -- (-0.271032,0.571768) -- (-0.358801,0.499454) -- (-0.432841,0.435322) -- (-0.493151,0.379373) -- (-0.556072,0.314869) -- (-0.621605,0.241810) -- (-0.655055,0.198875) -- (-0.656422,0.186063) -- (-0.656433,0.170849) -- (-0.655086,0.153232) -- (-0.653095,0.142539) -- (-0.650459,0.138771) -- (-0.640382,0.132361) -- (-0.622861,0.123310) -- (-0.607174,0.116409) -- (-0.593319,0.111660) -- (-0.557798,0.113332) -- (-0.500610,0.121426) -- (-0.452032,0.131658) -- (-0.412062,0.144025) -- (-0.364223,0.160913) -- (-0.308513,0.182320) -- (-0.274427,0.196913) -- (-0.261963,0.204693) -- (-0.219585,0.244106) -- (-0.147291,0.315152) -- (-0.083355,0.380218) -- (-0.027778,0.439306) -- (0.034813,0.499785) -- (0.104416,0.561656) -- (0.144183,0.592164) -- (0.154114,0.591308) -- (0.168234,0.584545) -- (0.186542,0.571873) -- (0.199346,0.560001) -- (0.206647,0.548930) -- (0.215158,0.532070) -- (0.224882,0.509422) -- (0.230669,0.492976) -- (0.232519,0.482731) -- (0.234255,0.471409) -- (0.235874,0.459009) -- (0.236520,0.452096) -- (0.236193,0.450671) -- (0.234174,0.443436) -- (0.230463,0.430391) -- (0.227025,0.418443) -- (0.223860,0.407592) -- (0.219170,0.392402) -- (0.212958,0.372874) -- (0.208510,0.359346) -- (0.205829,0.351818) -- (0.200089,0.333863) -- (0.191293,0.305481) -- (0.184096,0.281697) -- (0.178498,0.262513) -- (0.171229,0.236207) -- (0.162289,0.202780) -- (0.154914,0.173406) -- (0.146199,0.135427);
\draw[draw=water,line width=.73pt] (0.146199,0.135427) -- (0.154866,0.111722) -- (0.163704,0.095456) -- (0.175602,0.078728) -- (0.185749,0.066323) -- (0.194145,0.058242) -- (0.209460,0.047757) -- (0.231695,0.034871) -- (0.249077,0.026404) -- (0.261608,0.022357) -- (0.280866,0.017273) -- (0.306851,0.011151) -- (0.325807,0.007232) -- (0.337734,0.005518) -- (0.352364,0.003811) -- (0.369697,0.002114) -- (0.380558,0.001324) -- (0.384945,0.001442) -- (0.393978,-0.000504) -- (0.407655,-0.004513) -- (0.418736,-0.008464) -- (0.427222,-0.012354) -- (0.436424,-0.016920) -- (0.446342,-0.022161) -- (0.451725,-0.025301) -- (0.452575,-0.026343) -- (0.453589,-0.031805) -- (0.454770,-0.041687) -- (0.455491,-0.050759) -- (0.455752,-0.059019) -- (0.453232,-0.071438) -- (0.447931,-0.088016) -- (0.442655,-0.099976) -- (0.437403,-0.107319) -- (0.426617,-0.118447) -- (0.410295,-0.133360) -- (0.397079,-0.144163) -- (0.386969,-0.150857) -- (0.369388,-0.159356) -- (0.344338,-0.169662) -- (0.325079,-0.176318) -- (0.311612,-0.179325) -- (0.291751,-0.184863) -- (0.265495,-0.192933) -- (0.246745,-0.199263) -- (0.235501,-0.203853) -- (0.223187,-0.209031) -- (0.209803,-0.214799) -- (0.202435,-0.218102) -- (0.201083,-0.218942) -- (0.194669,-0.223918) -- (0.183193,-0.233031) -- (0.172731,-0.241456) -- (0.163282,-0.249194) -- (0.152804,-0.257955) -- (0.141298,-0.267740) -- (0.134854,-0.273367) -- (0.133474,-0.274839) -- (0.128970,-0.282249) -- (0.121344,-0.295599) -- (0.114633,-0.307821) -- (0.108836,-0.318915) -- (0.101985,-0.334469) -- (0.094080,-0.354485) -- (0.089305,-0.368364) -- (0.087661,-0.376109) -- (0.085055,-0.388783) -- (0.081487,-0.406388) -- (0.078847,-0.419604) -- (0.077132,-0.428429) -- (0.074843,-0.440490) -- (0.071978,-0.455787) -- (0.069533,-0.469181) -- (0.066494,-0.486417);
\draw[draw=water,line width=.73pt] (0.066494,-0.486417) -- (0.047973,-0.483648) -- (0.034291,-0.480057) -- (0.019276,-0.474722) -- (0.007696,-0.469990) -- (-0.000449,-0.465864) -- (-0.012721,-0.457703) -- (-0.029121,-0.445510) -- (-0.040966,-0.435738) -- (-0.048255,-0.428388) -- (-0.059543,-0.418507) -- (-0.074828,-0.406094) -- (-0.086018,-0.397721) -- (-0.093114,-0.393388) -- (-0.103893,-0.387823) -- (-0.118356,-0.381025) -- (-0.128845,-0.376593) -- (-0.135360,-0.374529) -- (-0.149710,-0.370989) -- (-0.171894,-0.365976) -- (-0.190167,-0.362142) -- (-0.204530,-0.359488) -- (-0.220772,-0.356668) -- (-0.238892,-0.353681) -- (-0.249298,-0.352109) -- (-0.251989,-0.351951) -- (-0.263130,-0.350548) -- (-0.282722,-0.347900) -- (-0.300391,-0.345408) -- (-0.316138,-0.343072) -- (-0.336493,-0.339674) -- (-0.361456,-0.335214) -- (-0.377811,-0.332053) -- (-0.385558,-0.330190) -- (-0.404991,-0.322063) -- (-0.436110,-0.307670) -- (-0.462440,-0.294632) -- (-0.483982,-0.282949) -- (-0.510214,-0.267097) -- (-0.541138,-0.247076) -- (-0.560381,-0.233486) -- (-0.567945,-0.226327) -- (-0.580070,-0.204764) -- (-0.596758,-0.168797) -- (-0.609174,-0.137468) -- (-0.617317,-0.110776) -- (-0.624421,-0.077482) -- (-0.630486,-0.037584) -- (-0.632301,-0.012205) -- (-0.629865,-0.001346) -- (-0.624764,0.019116) -- (-0.616997,0.049181) -- (-0.610676,0.072932) -- (-0.605800,0.090369) -- (-0.600288,0.109793) -- (-0.594137,0.131204) -- (-0.590605,0.143267) -- (-0.589691,0.145981) -- (-0.583589,0.155692) -- (-0.572297,0.172400) -- (-0.561794,0.187259) -- (-0.552081,0.200269) -- (-0.534174,0.219233) -- (-0.508075,0.244149) -- (-0.487600,0.261828) -- (-0.472750,0.272268) -- (-0.452629,0.284645) -- (-0.427238,0.298956) -- (-0.410020,0.307627) -- (-0.400972,0.310656) -- (-0.388317,0.313891) -- (-0.372053,0.317332) -- (-0.357465,0.319269) -- (-0.338097,0.319916);
\draw[draw=water,line width=.73pt] (-0.338097,0.319916) -- (-0.317939,0.356506) -- (-0.303509,0.385479) -- (-0.288087,0.419032) -- (-0.276377,0.445684) -- (-0.268377,0.465436) -- (-0.259165,0.489342) -- (-0.248739,0.517401) -- (-0.242619,0.534758) -- (-0.240805,0.541415) -- (-0.233560,0.560976) -- (-0.220884,0.593443) -- (-0.209488,0.621627) -- (-0.199372,0.645527) -- (-0.180012,0.685245) -- (-0.151409,0.740779) -- (-0.128706,0.782729) -- (-0.111902,0.811097) -- (-0.080816,0.842083) -- (-0.035448,0.875688) -- (0.000184,0.894122) -- (0.026079,0.897384) -- (0.125748,0.827783) -- (0.299190,0.685320) -- (0.454583,0.545417) -- (0.591928,0.408072) -- (0.731929,0.263058) -- (0.874587,0.110375) -- (0.944377,0.030855) -- (0.941299,0.024498) -- (0.936658,0.018113) -- (0.930455,0.011702) -- (0.925973,0.008658) -- (0.923212,0.008980) -- (0.908974,0.009915) -- (0.883259,0.011461) -- (0.859680,0.012800) -- (0.838238,0.013932) -- (0.813663,0.015072) -- (0.785957,0.016221) -- (0.769786,0.016770) -- (0.765151,0.016719) -- (0.747736,0.014460) -- (0.717540,0.009992) -- (0.690550,0.005681) -- (0.666765,0.001527) -- (0.633883,-0.005664) -- (0.591903,-0.015893) -- (0.563050,-0.023743) -- (0.547324,-0.029216) -- (0.525810,-0.036406) -- (0.498507,-0.045314) -- (0.479870,-0.051224) -- (0.469898,-0.054136) -- (0.451414,-0.059088) -- (0.424417,-0.066079) -- (0.394999,-0.073359) -- (0.347238,-0.084709);
\draw[draw=brick,line width=.73pt] (0.347238,-0.084709) -- (0.361796,-0.105362) -- (0.373266,-0.121322) -- (0.386501,-0.139473) -- (0.396994,-0.153752) -- (0.404746,-0.164160) -- (0.415409,-0.178290) -- (0.428985,-0.196141) -- (0.438287,-0.208264) -- (0.443313,-0.214659) -- (0.451586,-0.228813) -- (0.463106,-0.250728) -- (0.471773,-0.268801) -- (0.477589,-0.283032) -- (0.483761,-0.299306) -- (0.490292,-0.317621) -- (0.493722,-0.328282) -- (0.494053,-0.331288) -- (0.492451,-0.341008) -- (0.488915,-0.357442) -- (0.485319,-0.371890) -- (0.481660,-0.384350) -- (0.442719,-0.440630) -- (0.368495,-0.540729) -- (0.298283,-0.631653) -- (0.232083,-0.713403) -- (0.153289,-0.798259) -- (0.061902,-0.886221) -- (0.006302,-0.930721) -- (-0.013509,-0.931760) -- (-0.103621,-0.863149) -- (-0.264033,-0.724890) -- (-0.409821,-0.590179) -- (-0.540986,-0.459014) -- (-0.674354,-0.306617) -- (-0.809927,-0.132986) -- (-0.875930,-0.030044) -- (-0.872363,0.002210) -- (-0.857865,0.042332) -- (-0.832434,0.090324) -- (-0.809535,0.120778) -- (-0.789166,0.133694) -- (-0.759799,0.149727) -- (-0.721433,0.168877) -- (-0.694380,0.181006) -- (-0.678638,0.186113) -- (-0.661235,0.191454) -- (-0.642170,0.197027) -- (-0.631536,0.199883) -- (-0.629333,0.200020) -- (-0.618170,0.201698) -- (-0.598046,0.204917) -- (-0.579615,0.207972) -- (-0.562878,0.210863) -- (-0.537653,0.216133) -- (-0.503940,0.223781) -- (-0.471622,0.232046) -- (-0.425240,0.245369);
\draw[draw=brick,line width=.73pt] (-0.425240,0.245369) -- (-0.420378,0.266114) -- (-0.415394,0.280979) -- (-0.408667,0.296880) -- (-0.402925,0.308960) -- (-0.398165,0.317220) -- (-0.387151,0.331491) -- (-0.369881,0.351774) -- (-0.355498,0.367330) -- (-0.344003,0.378160) -- (-0.327929,0.387537) -- (-0.307276,0.395461) -- (-0.292978,0.397738) -- (-0.285035,0.394366) -- (-0.276689,0.378351) -- (-0.267941,0.349693) -- (-0.263421,0.323563) -- (-0.263130,0.299961) -- (-0.263623,0.267639) -- (-0.264899,0.226597) -- (-0.266283,0.198562) -- (-0.267775,0.183534) -- (-0.269532,0.167018) -- (-0.271552,0.149012) -- (-0.272768,0.139049) -- (-0.273177,0.137130) -- (-0.274120,0.127180) -- (-0.275596,0.109199) -- (-0.276824,0.092707) -- (-0.277804,0.077703) -- (-0.278680,0.060562) -- (-0.279454,0.041282) -- (-0.279714,0.030071) -- (-0.279463,0.026930) -- (-0.276363,0.016682) -- (-0.270416,-0.000672) -- (-0.264770,-0.015944) -- (-0.259424,-0.029136) -- (-0.253260,-0.043528) -- (-0.246276,-0.059123) -- (-0.242170,-0.067664) -- (-0.240943,-0.069150) -- (-0.233641,-0.075577) -- (-0.220265,-0.086943) -- (-0.207897,-0.097232) -- (-0.196535,-0.106444) -- (-0.182596,-0.117106) -- (-0.166080,-0.129218) -- (-0.155730,-0.136368) -- (-0.151546,-0.138556) -- (-0.137715,-0.144557) -- (-0.114237,-0.154371) -- (-0.093540,-0.162803) -- (-0.075626,-0.169851) -- (-0.043866,-0.180767) -- (0.001740,-0.195549) -- (0.037047,-0.206372) -- (0.062056,-0.213236) -- (0.092133,-0.224250) -- (0.127278,-0.239415) -- (0.148886,-0.250702) -- (0.156955,-0.258111) -- (0.167670,-0.272245) -- (0.181029,-0.293102) -- (0.189961,-0.309642) -- (0.194465,-0.321864) -- (0.197452,-0.339504) -- (0.198922,-0.362561) -- (0.198097,-0.378830) -- (0.194976,-0.388309) -- (0.188198,-0.400425) -- (0.177764,-0.415177) -- (0.165637,-0.427096) -- (0.144909,-0.440724);
\draw[draw=brick,line width=.73pt] (0.144909,-0.440724) -- (0.125044,-0.435772) -- (0.110710,-0.434024) -- (0.095286,-0.433830) -- (0.083526,-0.434441) -- (0.075430,-0.435859) -- (0.064542,-0.439025) -- (0.050863,-0.443938) -- (0.041633,-0.447999) -- (0.036854,-0.451206) -- (0.031360,-0.457964) -- (0.025151,-0.468273) -- (0.021514,-0.476675) -- (0.020450,-0.483171) -- (0.024048,-0.495983) -- (0.032309,-0.515112) -- (0.040860,-0.530430) -- (0.049699,-0.541939) -- (0.068201,-0.554650) -- (0.096364,-0.568565) -- (0.119280,-0.576317) -- (0.136947,-0.577905) -- (0.170854,-0.565318) -- (0.221000,-0.538557) -- (0.260838,-0.511788) -- (0.290366,-0.485013) -- (0.325848,-0.451913) -- (0.367281,-0.412490) -- (0.392731,-0.387614) -- (0.402198,-0.377286) -- (0.414521,-0.363263) -- (0.429700,-0.345547) -- (0.439699,-0.333517) -- (0.444518,-0.327171) -- (0.454397,-0.313701) -- (0.469335,-0.293106) -- (0.481424,-0.276290) -- (0.490664,-0.263252) -- (0.510350,-0.234424) -- (0.540481,-0.189805) -- (0.565106,-0.153018) -- (0.584225,-0.124062) -- (0.602268,-0.084953) -- (0.619235,-0.035692) -- (0.626143,-0.002357) -- (0.622994,0.015050) -- (0.610584,0.039671) -- (0.588915,0.071505) -- (0.569457,0.093699) -- (0.552212,0.106254) -- (0.525755,0.121764) -- (0.490087,0.140230) -- (0.464090,0.151876) -- (0.447766,0.156701) -- (0.428397,0.161540) -- (0.405985,0.166391) -- (0.392394,0.168687) -- (0.387624,0.168427) -- (0.376130,0.166300) -- (0.357911,0.162306) -- (0.342613,0.158560) -- (0.330235,0.155060) -- (0.313596,0.149352) -- (0.292695,0.141435) -- (0.274724,0.133401) -- (0.252161,0.121174);
\draw[draw=brick,line width=.73pt] (0.252161,0.121174) -- (0.229722,0.099591) -- (0.212470,0.086532) -- (0.192925,0.074803) -- (0.177582,0.066907) -- (0.166441,0.062845) -- (0.145682,0.059275) -- (0.115306,0.056196) -- (0.091395,0.055240) -- (0.073947,0.056405) -- (0.048277,0.059404) -- (0.014384,0.064235) -- (-0.009788,0.068342) -- (-0.024240,0.071725) -- (-0.042154,0.076461) -- (-0.063529,0.082551) -- (-0.077050,0.086771) -- (-0.082717,0.089121) -- (-0.098202,0.092268) -- (-0.123507,0.096212) -- (-0.145235,0.098865) -- (-0.163384,0.100228) -- (-0.184401,0.101062) -- (-0.208284,0.101368) -- (-0.222389,0.100984) -- (-0.226717,0.099910) -- (-0.238565,0.095764) -- (-0.257934,0.088548) -- (-0.274569,0.082080) -- (-0.288470,0.076363) -- (-0.324014,0.057834) -- (-0.381200,0.026496) -- (-0.429753,-0.001062) -- (-0.469674,-0.024840) -- (-0.526060,-0.050500) -- (-0.598911,-0.078042) -- (-0.649659,-0.092886) -- (-0.678303,-0.095031) -- (-0.716031,-0.093900) -- (-0.762841,-0.089492) -- (-0.793951,-0.084142) -- (-0.809363,-0.077848) -- (-0.828271,-0.056395) -- (-0.850676,-0.019782) -- (-0.864717,0.012607) -- (-0.870393,0.040773) -- (-0.808991,0.137074) -- (-0.680511,0.301511) -- (-0.552972,0.447028) -- (-0.426374,0.573626) -- (-0.281890,0.702552) -- (-0.119521,0.833805) -- (-0.025226,0.897899) -- (0.000993,0.894834) -- (0.033260,0.883197) -- (0.071572,0.862990) -- (0.095647,0.844910) -- (0.105486,0.828957) -- (0.117679,0.804606) -- (0.132228,0.771856) -- (0.141429,0.748047) -- (0.145283,0.733177) -- (0.149207,0.716741) -- (0.153202,0.698737) -- (0.155153,0.688699) -- (0.155058,0.686624) -- (0.154355,0.675970) -- (0.153042,0.656736) -- (0.151816,0.639105) -- (0.150674,0.623076) -- (0.148836,0.599729) -- (0.146301,0.569063) -- (0.143749,0.540496) -- (0.139896,0.500792);
\draw[draw=brick,line width=.73pt] (0.139896,0.500792) -- (0.174636,0.497343) -- (0.197543,0.493450) -- (0.220196,0.487963) -- (0.236569,0.483195) -- (0.246661,0.479147) -- (0.301531,0.440169) -- (0.401178,0.366263) -- (0.492849,0.296554) -- (0.576542,0.231045) -- (0.663595,0.155658) -- (0.754006,0.070396) -- (0.799911,0.020396) -- (0.801309,0.005660) -- (0.779263,-0.036460) -- (0.733771,-0.105962) -- (0.688917,-0.166052) -- (0.644703,-0.216728) -- (0.592912,-0.271892) -- (0.533547,-0.331542) -- (0.498034,-0.364099) -- (0.486376,-0.369564) -- (0.473387,-0.375221) -- (0.459068,-0.381072) -- (0.451001,-0.384018) -- (0.449183,-0.384061) -- (0.441147,-0.381347) -- (0.426891,-0.375879) -- (0.413963,-0.370550) -- (0.402363,-0.365361) -- (0.381201,-0.349227) -- (0.350476,-0.322149) -- (0.326454,-0.298462) -- (0.309137,-0.278165) -- (0.286298,-0.253150) -- (0.257937,-0.223416) -- (0.239069,-0.204704) -- (0.229694,-0.197016) -- (0.203015,-0.179586) -- (0.159033,-0.152416) -- (0.121032,-0.129889) -- (0.089011,-0.112005) -- (0.048778,-0.093063) -- (0.000332,-0.073061) -- (-0.030679,-0.062590) -- (-0.044255,-0.061649) -- (-0.065453,-0.063477) -- (-0.094273,-0.068076) -- (-0.115457,-0.073009) -- (-0.129006,-0.078279) -- (-0.148210,-0.088802) -- (-0.173070,-0.104580) -- (-0.190425,-0.117260) -- (-0.200273,-0.126840) -- (-0.215820,-0.149521) -- (-0.237063,-0.185302) -- (-0.252758,-0.215241) -- (-0.262902,-0.239336) -- (-0.272508,-0.271526) -- (-0.281573,-0.311809) -- (-0.285300,-0.338859) -- (-0.283687,-0.352677) -- (-0.264203,-0.391324) -- (-0.226847,-0.454800) -- (-0.191396,-0.509500) -- (-0.157850,-0.555424) -- (-0.119845,-0.607516) -- (-0.077381,-0.665777) -- (-0.052940,-0.699362) -- (-0.046520,-0.708271) -- (-0.037772,-0.720451) -- (-0.026698,-0.735902) -- (-0.017032,-0.749435) -- (-0.004648,-0.766859);
\draw[draw=brick,line width=.73pt] (-0.004648,-0.766859) -- (-0.028501,-0.779212) -- (-0.046051,-0.784241) -- (-0.065247,-0.786064) -- (-0.080025,-0.785836) -- (-0.090382,-0.783558) -- (-0.127991,-0.746513) -- (-0.192851,-0.674701) -- (-0.250624,-0.606140) -- (-0.301312,-0.540829) -- (-0.353688,-0.462753) -- (-0.407752,-0.371911) -- (-0.434884,-0.316395) -- (-0.435081,-0.296207) -- (-0.424009,-0.260256) -- (-0.401668,-0.208543) -- (-0.379884,-0.168444) -- (-0.358660,-0.139962) -- (-0.331859,-0.104370) -- (-0.299484,-0.061670) -- (-0.278674,-0.034468) -- (-0.269428,-0.022762) -- (-0.255318,-0.005223) -- (-0.236344,0.018151) -- (-0.222552,0.034985) -- (-0.213940,0.045278) -- (-0.197766,0.062912) -- (-0.174031,0.087886) -- (-0.155300,0.106978) -- (-0.141574,0.120190) -- (-0.101495,0.153867) -- (-0.035064,0.208010) -- (0.022549,0.253956) -- (0.071346,0.291703) -- (0.126145,0.330316) -- (0.186947,0.369795) -- (0.221563,0.389239) -- (0.229992,0.388649) -- (0.253115,0.373231) -- (0.290932,0.342986) -- (0.323422,0.313926) -- (0.350584,0.286051) -- (0.381048,0.249153) -- (0.414812,0.203231) -- (0.434001,0.172598) -- (0.438617,0.157253) -- (0.442042,0.134422) -- (0.444277,0.104106) -- (0.444138,0.082355) -- (0.441627,0.069167) -- (0.436632,0.050836) -- (0.429155,0.027362) -- (0.423153,0.011172) -- (0.418627,0.002265) -- (0.408901,-0.012325) -- (0.393976,-0.032599) -- (0.376694,-0.053229) -- (0.347238,-0.084709);
\filldraw[fill=ink,draw=white,line width=.35pt] (0.347238,-0.084709) circle [radius=2.50pt];
\filldraw[fill=water,draw=white,line width=.35pt] (-0.128161,-0.433612) circle [radius=1.68pt];
\filldraw[fill=water,draw=white,line width=.35pt] (-0.035321,0.683087) circle [radius=1.68pt];
\filldraw[fill=water,draw=white,line width=.35pt] (0.146199,0.135427) circle [radius=1.68pt];
\filldraw[fill=water,draw=white,line width=.35pt] (0.066494,-0.486417) circle [radius=1.68pt];
\filldraw[fill=water,draw=white,line width=.35pt] (-0.338097,0.319916) circle [radius=1.68pt];
\filldraw[fill=brick,draw=white,line width=.35pt] (-0.425240,0.245369) circle [radius=1.68pt];
\filldraw[fill=brick,draw=white,line width=.35pt] (0.144909,-0.440724) circle [radius=1.68pt];
\filldraw[fill=brick,draw=white,line width=.35pt] (0.252161,0.121174) circle [radius=1.68pt];
\filldraw[fill=brick,draw=white,line width=.35pt] (0.139896,0.500792) circle [radius=1.68pt];
\filldraw[fill=brick,draw=white,line width=.35pt] (-0.004648,-0.766859) circle [radius=1.68pt];
\end{tikzpicture}}\par\smallskip
\small\textbf{Alternating.} Only $A_2,B_2$ miss.
\end{minipage}
\caption{Two drawings of $\cy{6}{6}$, each with 49 crossings. Dots denote original vertices. The two cycles share the larger dot. Appendix~\ref{sec:extra} gives the signed orders for every crossing.}\label{fig:two}
\end{figure}

\newpage
For a cycle of length $h$, set $\rho_h(i)=\min(i,h-1-i)$. The following conditions suffice for a specified pair to be the only miss.

\begin{thm}\label{place}
Let $s,t\ge6$ be even.
\begin{enumerate}[label=(\alph*)]
\item Every independent mixed pair $A_i,B_j$ can be the unique missed pair, with the possible exception $s=t=6$ and $\rho_s(i)=\rho_t(j)=1$.
\item For an independent pair $A_i,A_j$ with $i<j$, put $l=i$, $d=j-i$, $r=s-1-j$. It can be the unique missed pair if $d$ is even, or if $d$ is odd, $l+r\ge6$ and $(l,r)\ne(3,3)$. This applies also to the second cycle with the roles exchanged.
\end{enumerate}
\end{thm}
\begin{proof}
Mark the two edges of the missed pair. In the linear list of each cycle, count the unmarked edges before, between and after its marks. An unmarked interval of positive length can grow by any even number by Lemma~\ref{ops}. This includes intervals of length one incident with $o$. Reversing the traversal reverses the list, and we can interchange the two cycles.

For (a), a marked edge of distance zero or one can be put in position zero or one. If the distance is at least two, take the direction in which the position is even. Its right interval is odd and has length at least three. Thus the three starting interval pairs $(0,5),(1,4),(2,3)$ suffice. Two zero distances are forbidden by independence. Up to exchange, the distance classes $(2,2),(1,2),(0,2),(0,1)$ occur in \key{X1}--\key{X4}, respectively, with 2 representing distance at least two. The remaining class $(1,1)$ is realized by \key{X5} as soon as one cycle has length at least eight.

For (b) the intervals have lengths $(l,d-1,r)$. If $d$ is even, one outside length is odd and the other even. If one is zero, put it first and start from $(0,1,1)$ in \key{C46}. If both are positive, put the odd length first and use $(1,1,2)$ in \key{X6}. If $d$ is odd, put $l\le r$. Now $l,r$ have the same parity, and $d\ge3$. The three starting triples below cover the asserted range.
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
 l=0 & (0,2,6) &\key{X7}\\
 l\ \text{odd},\ r\ge5 & (1,2,5) &\key{X8}\\
 l\ \text{positive even},\ r\ge4 & (2,2,4) &\key{X9}
\end{array}
\]
Increase the intervals to their target lengths and lengthen the unmarked cycle as needed.
\end{proof}

\lowhead{The two dodecagons}
The theorem covers all 140 independent mixed pairs. In either cycle it covers 30 pairs at even distance in the linear list, nine at distance three and six at distance five. This gives $140+2(30+9+6)=230$ distinct choices. For example, with $A_0,A_2$ missed, the two six-edge paths indexed $3,\ldots,8$ on their respective cycles meet in all 36 crossings, and each of their edges meets every independent edge. There are 247 crossings overall. Whether 248 are possible remains open here.

\newpage
\appendix
\section{Signed words for Theorem~\ref{main}}\label{sec:codes}

In a C drawing the two cycles start and finish at vertex $0$. In a T drawing all three paths run from $0$ to $1$. In a D drawing the cycles start and finish at $0$ and $1$, respectively, and the last path runs from $0$ to $1$. Give the internal vertices consecutive unused numbers as encountered, reserving $0$ in C and $0,1$ in T and D. Name edges in path order, without restarting the alphabet. In \key{T222F} append five edges from vertices $0,\ldots,4$ to five new leaves in that order.

After the drawing name, list the positive rotations at vertices of degree at least three, in vertex order. After the bar, each space-separated word encodes one edge. Continuation lines begin at the first new edge they list.

\smallskip
\begingroup
\fontsize{8.8}{11.2}\selectfont
\begin{verbatim}
C33 ACDF | - fDe E b Bc B
C34 ACDG | Fe gDFe Ef b GBcA aCb eB
C44 ADEH | Fg GfDeH hEGf Fgb Bc HaBCd DcbA fCb
C46 ADEJ | iGHf FhgDeIJ jiEGHf FhgbI iBcGH CdbAJhi aBDceIJ FjaBDce gCbEdAF HfgCb
T122 ABD ACE | - - d C -
T123 ABD ACF | E Ef dE C cab B
T133 ABE ADG | - DFg eGF fbe DCG cDb Bec
T135 ABE ADI | gHfc gHfi IAFhGE egHf cDgIh HBAcDI iEBAcD dCabfE eBcGf
T222F ACEG BDFH ABI CDJ EFK | Jkh KGEjC bHfik KIg JbHi jICg JbHiKDF cJegiAK HGEjfCdk
      KFIhBega jCdIgAhb
T224 ACE BDH | GFh fceG GhBF fGe BGDH ahBcD debac CFAe
T333 ADG IFC | HFCi dIgHFe Eadhg FHCiB IcBgH bahdg FCIBE ebaFdC DAebg
D331 ACG DFG | Fe EGdF fDe Bc CgbA aCb Eb
D332 ACG DFH | hfD GdhEf FeHD aGBc hCbG gBcA bdFe BcEA
D341 ACH DGH | dEGf HdEGf FgeD BcA aCbGH hBcA aCbe bFe
D342 ACH DGI | eDiFg HeDiFg GfIdE aCbh HBcAGI iaCbH hBcAe beDGf BcAFe
D441 ADI EHI | eFHg DIeFHg GhfEi bGhfE BcdA aDCbHI iBcdA aDCbf CbGf
D442 ADI EHJ | eHfgJ DjGFhIE ieHfgJ bjGFhE dACIb jdACbIh jdACbI FiBcaD CebHfg BcaDGF
D461 ADK EJK | IgFjEh HeJfGiDk KIgFjEh HeJfGib HaBDcgI ikHaBDcj JCdbAiKE CdbAeJfK
      FekGaBDc gFCdbAh BcgIhF
D462 ADK EJL | gFILehJ DjHElifKG gkFILehJ bjHElifG GdACbiHk KlhJiBcaD dAKCbILeJ
      jdACbkFLe ElBcaDgkF fKBcaDHg gCbIjHEf FhIBcaDg
\end{verbatim}
\endgroup

\noindent
To verify a line, first compare the two words for each pair of edges. Each occurrence is unique, reciprocal and of opposite sign, and its edges have disjoint endpoint sets. The independent pairs with no occurrence must be the listed misses. For an edge $i$ with $h_i$ letters use segments $0,\ldots,h_i$. Denote their two directions by $(i,k,\pm1)$. At letter $k$ of $i$ (counted from 1) the ends are $(i,k,+1)$ and $(i,k-1,-1)$. The ends of the whole edge are $(i,0,+1)$ and $(i,h_i,-1)$. This specifies the rotation permutation $\sigma$ using Lemma~\ref{rotation}. An explicit face count is
\begin{center}
\begin{tabular}{l}
\key{U = all directed segments, F = 0}\\
\key{while U is nonempty, take d in U and increase F by one}\\
\key{\qquad while d belongs to U}\\
\key{\qquad\qquad remove d from U}\\
\key{\qquad\qquad d = sigma(reverse(d))}.
\end{tabular}
\end{center}
Here reversal changes only the sign of the last coordinate. Appendix~\ref{sec:check} supplies a verifier for the face counts.

\newpage
\section{Additional drawings of two cycles}\label{sec:extra}

The format is the same as in Appendix~\ref{sec:codes}. The second cycle always has length six. All first cycles have length six except \key{X5}, of length eight, and \key{X7} through \key{X9}, of length ten. The pairs in the second column below have local zero-based indices.

\begin{center}
\small\setlength{\tabcolsep}{9pt}
\begin{tabular}{cllrrrr}
\toprule
Code & Missed pairs & Rotation & $x$ & $V'$ & $E'$ & $F$\\
\midrule
\key{X1} & $(A_{2},B_{2})$ & alternating & 49 & 60 & 110 & 52 \\
\key{X2} & $(A_{1},B_{2})$ & alternating & 49 & 60 & 110 & 52 \\
\key{X3} & $(A_{0},B_{2})$ & alternating & 49 & 60 & 110 & 52 \\
\key{X4} & $(A_{0},B_{1})$ & alternating & 49 & 60 & 110 & 52 \\
\key{X5} & $(A_{1},B_{1})$ & alternating & 72 & 85 & 158 & 75 \\
\key{X6} & $(A_{1},A_{3})$ & touching & 49 & 60 & 110 & 52 \\
\key{X7} & $(A_{0},A_{3})$ & touching & 99 & 114 & 214 & 102 \\
\key{X8} & $(A_{1},A_{4})$ & touching & 99 & 114 & 214 & 102 \\
\key{X9} & $(A_{2},A_{5})$ & touching & 99 & 114 & 214 & 102 \\
\key{X10} & $(A_{0},B_{1}), (A_{0},B_{4})$ & touching & 48 & 59 & 108 & 51 \\
\key{X11} & $(A_{0},A_{2})$ & touching & 49 & 60 & 110 & 52 \\
\bottomrule
\end{tabular}
\end{center}
\begingroup
\fontsize{8.7}{11.0}\selectfont
\begin{verbatim}
X1 AGFL | dICjkHe EdhIKlgFJ fGEhjKLa jAlfGkHBi IbAKlJcgH hCjbKiD dIkBJcE eFCjLkadB
      DebKgFLa DAlHegFbC cfGiDAHeb BEhJciD
X2 AGFL | ICeDkJh HgFLjdek HKEagFLjI iBHlfKagj JGAciBHlK kDJhbci ICeDkJB bAFLjdekc
      KEagFLDc CBHlfageD GAdciBHFe EDJhbci
X3 AGFL | eCkHJD gdFLeiHkJ jhKaEgFLI lfBHajKig GcAIBljHK kJhbDic CeDIkJB dFjeLbkCa
      KDgFLceB lEHfbCaDg GdiAcHBFe hJEbDic
X4 AGFL | ICekDJ gjdFeLkIh HKEagFLjI ilfBHaKgj JGAcilBHK khbDJci ICeDkJB jdcBFeLk
      bKEDcagFL ClfeDBHag GdAciBHFe hbEDJci
X5 AIHN | CEKlJfgDm MnGFhLikde HNagmEJFLik BKIlHfNgamj cMGiBHNaKlJ AnDbhcjMiKl
      LkIeCJADnbM mFBdjLkec EgFmKLCBd lHNaegmDcF iMfGCBdHNae EAnhJDbcigF kIfeCJDAbHg
      BGdFjLkec
X6 AFGL | IjkdHCE eFhIgKLj JlkeGaFhI ifAHgKLj JlkCGiHaB bchDKJi IkBecDJ LjkdaFCBe
      EbcDKgLaF fABceDHlg dECbGifAH JhdECbi
X7 AJKP | HmNlIoecFg OGpiLnDfEMhKj HeGfmJkAOipLn FbhNlIPoMKjG gCmJkAOipLnbh HBdNlIPoaMKjC
      cEdJkmAObpiLn DfENBPacJklOM modGBfPCEanKl LNoecMFgDhB bHdGfmCEOni IjNApecFbgDHO
      hIodGfKjCEApb hdGBfCEPalIKj JkAecFgbDMlhI dGBfiCELnMh
X8 AJKP | FDgHNmOleIc iLopFDKgjHNm JkMnPhGefOlIA iFhGLoMnaJkbP CIgpNmKjOlAh HdLoMnaJkbPCI
      EicpKBjANmOld DfELoMnabJkPC GefpNOmKlcBDa LoEcMnhBGdf FDbgHNmCeOi IjEAhGdfbCopN
      PIoEcKjBAhGdf FDgHabJkCeilP LcBFDgHaeJkMi mnLIEchGdfB
X9 AJKP | ngDMfHIEcol LOempFihGNKDj gJkHnLOAemip hFPaGMJbkInLO golPMBCaihJkn NKjAmpdHIbLO
      EolNKijCmdApb BfDPMaEolJNcK GkdnBfPCMaEol hLOeFcGBdmN nMbDIghCfEo OnjHIcGdfEAbP
      pOeBCihFaGdJk KjApbIDgChfEL lKjHIcGdfEAbm MleBiChFdGN
X10 AFGL | CeDJi IldFHgjeK iLEakHFgJ GhfBjKiLa AclIkBJGh bDjHcKi IkCJdBe EbDjfLkc
      KFgeCDLbA alFHgcBeD dbEGfiCH hJBidcE
X11 AFGL | IjHkdE eFDhIgKLj JlkGiHeF bfAhIgKLj JlkGiHaBC cbDKhJi IkBceDJ LjaFkBceD
      dECbKgLaF fABceDHlg dECbGiHfA JhdECbi
\end{verbatim}
\endgroup

\noindent
Each line satisfies the same check as in Lemma~\ref{rotation}. In \key{X10} both misses involve the same edge $A_0$. The other edges of that cycle and four edges of the second cycle remain clean. Thus both cycles may be lengthened even in this case.

\newpage
\section{A verifier for the signed tables}\label{sec:check}
Save the listing as \key{check.py}. Run \key{python check.py main.tex} with Python 3.13 on this article's source. For each drawing it prints the missed pairs in global labels, then $x,V',E',F$.
\begingroup
\fontsize{7.8}{8.6}\selectfont
\begin{verbatim}
import sys, re
from itertools import combinations
from pathlib import Path
data = Path(sys.argv[1]).read_text(encoding='ascii')
def check(row):
    left, right = row.split('|')
    key, *rot = left.split()
    # Assign consecutive labels to directed edges along each path.
    kind = key[0]
    if kind == 'X':
        s = {5:8, 7:10, 8:10, 9:10}.get(int(key[1:]), 6)
        lengths, kind = [s, 6], 'C'
    else:
        lengths = [int(x) for x in key if x.isdigit()]
    ends = dict(C=[(0,0)]*2, D=[(0,0),(1,1),(0,1)], T=[(0,1)]*3)
    E, n = [], (1 if kind == 'C' else 2)
    for size, (a,b) in zip(lengths, ends[kind]):
        p = [a]+list(range(n,n+size-1))+[b]
        E.extend(zip(p,p[1:]))
        n += size-1
    if key == 'T222F':
        E.extend((i,i+5) for i in range(5))
        n += 5
    W = ['' if t == '-' else t for t in right.split()]
    assert len(E) == len(W)
    label = lambda i: chr(65+i)
    turn, tip, gaps, x = {}, {}, [], 0
    def cycle(r):
        for a,b in zip(r,r[1:]+r[:1]):
            assert -a not in turn
            turn[-a] = b
    for i,(a,b) in enumerate(E):
        w = W[i].upper()
        assert len(set(w)) == len(w) and label(i) not in w
        assert set(w) <= set(map(label,range(len(E))))
        tip[a,i], tip[b,i] = x+1, -(x+len(w)+1)
        x += len(w)+1
    for a in range(n):
        r = [i for i,e in enumerate(E) if a in e]
        if len(r) > 2:
            t = [ord(h)-65 for h in rot.pop(0)]
            assert sorted(t) == r
            r = t
        cycle([tip[a,i] for i in r])
    assert not rot
    def at(i,j):
        k = W[i].upper().find(label(j))
        if k < 0: return None
        h = tip[E[i][0],i]+k
        return h+1, -h, W[i][k].isupper()
    for i,j in combinations(range(len(E)),2):
        p,q = at(i,j),at(j,i)
        if set(E[i]) & set(E[j]): assert p is q is None
        elif p is q is None: gaps.append(label(i)+label(j))
        else:
            assert p and q and p[2] != q[2]
            if not p[2]: p,q = q,p
            cycle([p[0],q[0],p[1],q[1]])
    assert set(turn) == set(turn.values()) == set(range(-x,x+1))-{0}
    f = 0
    while turn:
        h = k = next(iter(turn))
        while k in turn: k = turn.pop(k)
        assert h == k
        f += 1
    c = (x-len(E))//2
    assert n+c-x+f == 2
    print(key, gaps, c, n+c, x, f)
lines = re.findall(r'(?m)^[CDTX]\d+F? [A-Z ]+\| .*(?:\n      .*)*', data)
assert len(lines) == 30
for line in lines: check(line)
\end{verbatim}
\endgroup

\newpage
\section{Reproducibility and scope}\label{sec:reproduce}
The finite part of the proof consists of thirty explicit drawings. Appendix~\ref{sec:codes} supplies the nineteen drawings for Theorem~\ref{main}. Appendix~\ref{sec:extra} supplies eleven more for the rotation and position results. The verifier in Appendix~\ref{sec:check} uses only the Python standard library. It checks the local rotations, reciprocal signs, independence of the crossing edges and Euler characteristic. The printed missed pairs and counts can be compared directly with the two tables after converting the local labels of Appendix~\ref{sec:extra} to consecutive letters.

The search used Boolean satisfiability to find candidate crossing orders. Only the positive examples enter the proof. The classification of the cores and the two drawing operations extend the finite checks to arbitrary graph size.

\lowhead{Scope}
For $\cy{12}{12}$ the argument leaves a gap of one in the maximum crossing number. For the eighteen independent pairs outside the sufficient conditions of Theorem~\ref{place}, this construction supplies no decision about a prescribed sole miss. The lower bound and its sharpness in the cases of Corollary~\ref{cor:exact} do not require such a decision.

\lowhead{Methodology and AI disclosure}
The manuscript was generated primarily by OpenAI Codex. It was used to search the literature, develop the constructions and proofs, generate candidate crossing orders using a SAT solver, implement face counts and segment checks, prepare the figures and draft the text. At submission, no part of this work has been checked and understood by a human.


\begin{thebibliography}{9}
\setlength{\itemsep}{.22em}
\bibitem{chimani}
M. Chimani, S. Felsner, S. Kobourov, T. Ueckerdt, P. Valtr and A. Wolff,
\emph{On the maximum crossing number},
J. Graph Algorithms Appl. \textbf{22} (2018), 67--87.
\href{https://doi.org/10.7155/jgaa.00458}{doi:10.7155/jgaa.00458}.
\bibitem{fil}
I. Filkovi\'c, \emph{Conway's thrackle conjecture: an upper bound of $6n/5$},
preprint (2026).
\href{https://arxiv.org/abs/2612.39642}{arXiv:2612.39642}.
\bibitem{lps}
L. Lov\'asz, J. Pach and M. Szegedy,
\emph{On Conway's thrackle conjecture}, Discrete Comput. Geom.
\textbf{18} (1997), 369--376.
\href{https://doi.org/10.1007/PL00009322}{doi:10.1007/PL00009322}.
\bibitem{mn}
G. Misereh and Y. Nikolayevsky,
\emph{Annular and pants thrackles}, Discrete Math. Theor. Comput. Sci.
\textbf{20} (2018), no.~1, article 16.
\href{https://doi.org/10.23638/DMTCS-20-1-16}{doi:10.23638/DMTCS-20-1-16}.
\bibitem{song1}
X. Song, \emph{Overlaps of twelve-cycles in thrackles and edge-disjoint packings near the $6/5$ bound}, preprint (2026).
\href{https://hexagonmath.org/abs/2612.10511v1}{Hexagon 2612.10511v1}.
\bibitem{song2}
X. Song, \emph{A $568/477$ upper bound for thrackles via cycle overlaps and dual cuts}, preprint (2026).
\href{https://hexagonmath.org/abs/2612.11292v1}{Hexagon 2612.11292v1}.
\end{thebibliography}
\end{document}